\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array}
\usepackage{xcolor,hyperref}
\definecolor{labblue}{HTML}{214761}
\definecolor{labteal}{HTML}{2D6F73}
\hypersetup{colorlinks=true,linkcolor=labblue,citecolor=labteal,urlcolor=labteal,
  pdftitle={Standing Schrodinger-Poisson Convergence from a Reciprocal C19 Lattice Action},
  pdfauthor={Greg D. Partin}}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\ii}{\mathrm i}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\code}[1]{\texttt{\small #1}}
\newcommand{\st}{\mathcal S}
\newtheorem{theorem}{Theorem}
\title{\bfseries Standing Schr\"odinger--Poisson Convergence from a Reciprocal C19 Lattice Action\\[0.4em]
\large A nonzero localized continuum profile and joint uniform slow-time tracking in Lean 4}
\author{Greg D. Partin\\\small Emergent Physics Lab, Los Angeles, California, USA\\
\small \href{https://orcid.org/0009-0004-0327-6528}{ORCID 0009-0004-0327-6528}}
\date{December 28, 2026 \quad Version 1.0}
\begin{document}
\maketitle
\begin{abstract}
We formalize in Lean 4 a standing Schr\"odinger--Poisson limit of the
exact centered update of a reciprocal two-field cubic-lattice action.
The continuum reference is constructed by radial shooting, rather than
assumed as an existence axiom. One fixed nonzero weighted localized profile
satisfies the two stationary continuum equations, with an explicit positive
rescaled central matter norm. At every sufficiently fine compatible mesh
and time step, only two initial layers are prepared; both complex fields
then follow the full native centered recurrence on the infinite lattice.
A joint carrier-adjusted energy estimate controls both nonlinear force
remainders, including regulator feedback and the Coulomb tail of the
reference, without requiring its displacement to be square summable.
After division by the weak matter scale $\varepsilon^2$, the errors
against the centered standing comparison are uniformly
$O(\sqrt{\varepsilon})$ across all sites and any prescribed finite
slow-time interval. The demodulated matter phase converges to its continuum
standing phase; a separate theorem proves vanishing of the combined bound.
The result concerns a single selected profile in a polarized invariant
sector, not general evolving Schr\"odinger--Poisson data, a stable particle
or a physically calibrated gravity law. The exact owner source and accepted
LeanPool project are identified for independent checking.
\end{abstract}
\noindent\textbf{Keywords:} Lean 4; formal verification; C19 lattice;
Schr\"odinger--Poisson; Choquard equation; discrete continuum limit;
nonlinear stability; slow time.

\section{Question and contribution}
The stationary Schr\"odinger--Newton or Choquard problem has a substantial
analytic literature, including radial shooting constructions
\cite{Choquard} and existence and decay results
\cite{Moroz}. Related nonrelativistic limits of continuum
coupled wave systems have also been established \cite{Bechouche}.
The question here is different: can one specific two-field lattice action
with fixed parameters produce both the standing matter equation and its
self-consistent Poisson source as a controlled joint limit of one freely
evolving native history? A local Taylor residual, a Green-function
construction with prescribed matter, or convergence of a linearized
free field is not sufficient to settle that question.

This paper is an exposition of the checked formalization rather than a
claim to discover the Schr\"odinger--Poisson system. The proof combines a
localized continuum existence argument, exact scalar reductions of both
native force rows, weighted infinite-lattice consistency, nonlinear
propagation on the slow time scale, and an exact centered phase readout.
The same continuum profile supplies every step of the final certificate.
The quantifier order is important: the radial shooting amplitude,
profile and nonzero dilation are chosen before the time horizon and
the mesh. They are not retuned to a vanishing rescaled amplitude as the
window grows.

\section{Shared two-field action}
At each site $i\in\Z^3$, let $\Psi_i,\chi_i\in\C^3$. The C19 stencil
contains the center and eighteen noncentral neighbors: six faces of
weight 2, and twelve edges of weight 1. The center cancels in
differences. Write $v$ for a noncentral neighbor displacement, $w_v$ for
its weight, and define
\begin{align}
 (Lf)_i&=\sum_v w_v(f_i-f_{i+v}), \qquad
 \st=-2L,\nonumber\\
 \rho_{\Psi,i}&=\norm{\Psi_i}^2,\quad
 \rho_{\chi,i}=\norm{\chi_i}^2,\quad
 W_i=\chi_i\times\Psi_i,\nonumber\\
 G_i&=(LW)_i,\quad H_i=(L\chi)_i.
\label{eq:local}
\end{align}
The V3.7 (FlatV37, Paper 45 V40.5) action used by the owner proof has
$\chi_0=19$, $\kappa=19$ and equal kinetic weight $B=1$ \cite{Core}.
Its kinetic and potential expressions in directed-bond convention are
\begin{align}
 K_{\rm kin}&=\frac12\sum_i(\norm{\dot\Psi_i}^2+\norm{\dot\chi_i}^2),\nonumber\\
 U&=\sum_i\left[
 \frac{(\rho_{\chi,i}-361)^6}{4\,19^8}
 +\frac12\rho_{\chi,i}\rho_{\Psi,i}
 +\frac14\rho_{\Psi,i}^2\right]\nonumber\\
 &\quad+\sum_{i,v}\frac{w_v}{2\,19^2}
       \norm{W_{i+v}-W_i}^2
 +\frac12\sum_{i,v}w_v\norm{\chi_{i+v}-\chi_i}^2.
\label{eq:action}
\end{align}
These expressions specify the local variational force; the infinite
lattice convergence proof uses the imported pointwise centered recurrence
and justified relative-energy sums, not an assumption of finite
unrenormalized total action for arbitrary infinite configurations. The
complete acceleration rows are
\begin{align}
 F_{\Psi,i}&=-(\rho_{\Psi,i}+\rho_{\chi,i})\Psi_i
       -\frac{2}{361}(G_i\times\overline{\chi_i}),\nonumber\\
 F_{\chi,i}&=-\left[\rho_{\Psi,i}
       +\frac{3(\rho_{\chi,i}-361)^5}{19^8}\right]\chi_i
       -\frac{2}{361}(\overline{\Psi_i}\times G_i)-2H_i.
\label{eq:force}
\end{align}
With $q=(\Psi,\chi)$ the update at native step $h$ is
\begin{equation}
 q^{n+2}=2q^{n+1}-q^n+h^2F(q^{n+1}).
\label{eq:recurrence}
\end{equation}
Neither a Poisson solution nor a separate envelope equation is inserted
into \eqref{eq:recurrence}.

The polarized sector uses transverse matter and axial regulator with
unused components zero. The owner theorem \code{native\_step}
identifies its two complex scalar profiles $p_i,c_i$ with the
unrestricted native step; \code{standing\_live\_native\_history}
identifies every layer of the infinite history with that same recurrence.
In scalar notation let $g(y)=3(y-361)^5/19^8$. Their exact force laws are
\begin{align}
 F_p(p,c)_i&=-(|p_i|^2+|c_i|^2)p_i
     +\frac{\overline{c_i}}{361}\st(cp)_i,\nonumber\\
 F_c(p,c)_i&=-(|p_i|^2+g(|c_i|^2))c_i
     +\st c_i+\frac{\overline{p_i}}{361}\st(cp)_i .
\label{eq:scalar}
\end{align}
The reference regulator is real but the live axial regulator is
complex. The second equation is not solved statically after launch.
The exact identities \code{psiForce\_explicit} and
\code{chiForce\_explicit} retain the full product stencil and
reciprocal force.

\section{Weak scaling and stationary equations}
Set $\varepsilon>0$, $e=\varepsilon^2$, $X=\varepsilon i$ and slow
coordinate time $\tau=e n h$. For a sampled envelope $A$ and real
regulator shift $V$, use $p=eA$, $c=19+eV$. The stencil second
moment satisfies $\sum_v w_v v_av_b=12\delta_{ab}$; thus for
smooth samples
$\st f=12\varepsilon^2\Delta f+O(\varepsilon^4)$
under the supplied local Taylor bounds. The fourth-order remainder
is retained in the proof.

Let $K=\st A/e$, $P=\st(VA)/e$, and $U_s=\st V/e$
at the sampling site. The exact weak force expansions are
\begin{align}
 F_p(eA,19+eV)&=-361eA+e^2(K-38VA)+e^3R_p,\nonumber\\
 F_c(eA,19+eV)&=e^2(U_s-19|A|^2)+e^3R_c,\label{eq:expansion}\\
 R_p&=\frac{VK}{19}+\frac{(19+eV)P}{361}
           -(V^2+|A|^2)A,\nonumber\\
 R_c&=-|A|^2V+\frac{\overline A(19K+eP)}{361}
   -\frac{3e^2(38V+eV^2)^5(19+eV)}{19^8}.\nonumber
\end{align}
The full tails, including the flat well, are present in
\code{psi\_force\_expansion} and \code{chi\_force\_expansion}.
At leading order after removing the exact discrete rest phase, the
matter residual is that of
\begin{equation}
 \ii\,\partial_\tau A=-\frac6{19}\Delta A+VA,
 \qquad \Delta V=\frac{19}{12}|A|^2.
\label{eq:SP}
\end{equation}
The theorem \code{joint\_residual\_bounds} supplies joint consistency
under explicit spatial and temporal sampling hypotheses. It is a
local comparison estimate, not in itself a general convergence theorem.

For $A(\tau,X)=\exp(-\ii\lambda\tau)A_0(X)$, $V=V(X)$ and $A_0$
real, the stationary equations read
\begin{equation}
 12\Delta A_0-38VA_0+38\lambda A_0=0,\qquad
 12\Delta V-19A_0^2=0.
\label{eq:stationary}
\end{equation}
The matter density appearing in the regulator row comes from the same
profile as the matter equation. We now require actual localized continuum
data meeting \eqref{eq:stationary}, rather than treating smoothness and
decay as assumptions of the headline result.

\section{Constructing the localized standing comparison}
The proof follows the radial shooting normalization of Choquard, Stubbe
and Vuffray \cite{Choquard}. Let $u(r),w(r)$ be the radial profiles
with central values $u(0)=a$, $w(0)=0$, and regular origin data.
They obey
\begin{equation}
 u''+\frac2r u'=(w-1)u,\qquad
 w''+\frac2r w'=u^2,\qquad r>0.
\label{eq:shoot}
\end{equation}
The construction uses a convergent even origin series in $s=r^2$,
where the differential operator is $4s\,\mathrm d^2/\mathrm ds^2+
6\,\mathrm d/\mathrm ds$. The coefficient recurrence advances from
$(a,0)$ with denominator $(n+1)(4n+6)$. The same local germ extends
by a logarithmic-radius flow for $(r,u,ru',w,rw')$.
Continuation, uniqueness and joint continuous dependence are verified
in these coordinates.

The selection distinguishes strict first zeros of matter from strict
first turns of its slope while matter remains positive. Low and high
central amplitudes supply the distinct exit classes (the sufficient
large-amplitude comparison threshold in the normalized equations is
500). Origin-series and flow dependence make those classes open,
while the defining first exits make them disjoint. Connectedness yields
a shot with neither exit. The continuation and exterior estimates
give a finite potential limit $\ell>1$, an exponentially bounded matter
tail and an exterior Coulomb bound on $\ell-w(r)$. The squared-radius
construction gives regular Cartesian derivatives across $r=0$.

The actual weighted witness is expressed in shooting coordinates:
\begin{align}
 A_0(X)&=\frac{6\sqrt2}{19}\,u(|X|),\nonumber\\
 V_0(X)&=\frac6{19}\bigl(w(|X|)-\ell\bigr),\nonumber\\
 \lambda_0&=-\frac6{19}(\ell-1).
\label{eq:profile}
\end{align}
Substitution of \eqref{eq:shoot} yields exact cancellation in
\eqref{eq:stationary}. The same coefficient relation follows from
the normalized system $-\Delta Q+Q=V_QQ$,
$-\Delta V_Q=Q^2$ after scaling, checked in
\code{choquard\_standing\_coefficients}.

The theorem \code{choquard\_weighted\_standing\_profile} constructs
one profile of \eqref{eq:profile} with $a>0$ and a finite common
weight bound $M\ge0$. The \code{StandingWeightedProfile}
certificate includes $C^4$ regularity of both profiles, the two
global Cartesian equations, decay
\begin{equation}
 |A_0(X)|\le \frac{M}{(1+|X|_1)^3},\qquad
 |V_0(X)|\le \frac{M}{1+|X|_1},
\end{equation}
and the corresponding weighted bounds on
$\Delta A_0$, $\Delta(V_0A_0)$, first directional derivatives of
both profiles, and fourth derivatives of $A_0,V_0,V_0A_0$.
The first derivatives are controlled by $(1+|X|_1)^{-2}$ and the
Laplacian and fourth-derivative bounds by $(1+|X|_1)^{-3}$,
including the required local line segments in stencil directions.
The central amplitude is
\begin{equation}
 A_0(0)=\frac{6\sqrt2}{19}\,a>0 .
\label{eq:central}
\end{equation}
The positive central value and weighted localization are the
nonvanishing claims used here. We do not assert a separate
pointwise positivity, uniqueness or variational ground-state
minimality theorem for the continuum comparison.

\section{Exact standing preparation and joint residuals}
Let $b\in(0,1]$ be one fixed dilation parameter, and denote the
small scalar parameter in the Lean main theorem by $t>0$
(distinct from time). Then $\varepsilon=t^2$, $m=bt$ and the
fixed continuum spatial dilation is $b^2$. Define
\begin{align}
 p_i&=m^4A_0(m^2 i),&
 c_i&=19+m^4V_0(m^2 i),\nonumber\\
 k&=361+38m^4\lambda_0,&
 \omega&=b^4\lambda_0.
\label{eq:sampling}
\end{align}
Equivalently the rescaled continuum profiles at $X=t^2i$ are
$b^4A_0(b^2X)$ and $b^4V_0(b^2X)$ with frequency $\omega$.
The stationary system is invariant under this simultaneous rescaling.
The central sample norm divided by $t^4$ is the positive constant
$(6\sqrt2/19)b^4a$ independent of refinement.

The exact centered oscillator root of squared frequency $k$ is
\begin{equation}
 r_h(k)=1-\frac{h^2 k}{2}
       -\ii h\sqrt{k(1-h^2 k/4)} .
\label{eq:root}
\end{equation}
In the admitted parameter range the roots at $k$ and at $361$ have
unit modulus. Write $w_h=r_h(k)$, $z_h=r_h(361)$ and take
the reference layers $Q_{\rm ref}^n=(w_h^n p,c)$. Let
$Q_{\rm live}^0=Q_{\rm ref}^0$ and
$Q_{\rm live}^1=Q_{\rm ref}^1$.
All later live layers use both scalar rows of \eqref{eq:scalar}
and \eqref{eq:recurrence}. The exact identities
\code{standing\_live\_initial\_layers} and
\code{standing\_live\_native\_history} enforce that distinction.

For the centered comparison defect after division by $h^2$,
the phase identity $w_h+\overline{w_h}=2-h^2k$ eliminates
the temporal discretization error of the comparison carrier.
The matter row is the spatial residual $-kp-F_p(p,c)$ times
$w_h^{n+1}$, and the regulator row is $-F_c(p,c)$, independent
of $n$. These are exact \code{standing\_normalized\_defects};
both nonlinear forces are evaluated at the same samples.
The stationary equations remove the leading residual, leaving
the fourth-order stencil error and tails in \eqref{eq:expansion}.
Under the weighted certificate, the pointwise normalized defects
are bounded by order $\varepsilon^6$ times a spatially decaying
envelope.

\section{Weighted norms and live nonlinear propagation}
A pointwise Taylor bound does not give a whole-lattice square-sum
estimate. A localized profile at $X=\varepsilon i$ occupies a
volume of order $\varepsilon^{-3}$ in site coordinates.
The weighted summation theorem converts the order $\varepsilon^6$
pointwise residual to order $\varepsilon^{9/2}$ in the
lattice $\ell^2$ norm, by finite-subset estimates uniform over
the whole lattice. The weighted reference theorem controls both
normalized defects, with constants fixed before the slow horizon.

The regulator shift has Coulomb-type decay, so an $\ell^2$ bound
on the displacement itself is neither imposed nor inferred.
Instead the lattice bond energy controls the sixth-power norm:
for a decaying field, the sum of its sixth powers is bounded by
512 times the cube of its directed C19 bond energy. The proof uses
the three positive face directions and removes an amplitude cutoff.
The quiet far field of the two initial layers propagates to each
finite native layer. Bond differences, the matter $\ell^2,\ell^3$
norms and the regulator $\ell^6$ norm suffice for the coupled force
and work estimates.

The carrier-adjusted link energy uses time increments after removing
the rest carrier for matter and adjacent-layer spatial bond pairings.
The relative energy adds both link energies, a phase-normalized relative
matter charge with coefficient $4\varepsilon^2$, and the leading
reciprocal onsite contribution at the endpoints.
For $0<h\le1/32$ in the admitted weak-field range, coercivity controls
both adjusted increments, both bond energies and the scaled matter norm.
The leading onsite work accounts for both reciprocal forces, leaving
explicit reference variation, carrier alignment and force-centering terms,
higher onsite terms and the relative charge input. Infinite-lattice
summation by parts cancels directed fluxes once summability is
established via bond and work-direction norms.

\code{slow\_step\_feedback\_bound} bounds the remaining work using
actual live inputs, including the full flat-well and exterior-area
corrections. \code{incoming\_energy\_controls\_middle} and
\code{live\_outgoing\_from\_reference} derive next-layer bounds
from an incoming admissible link and reference estimates; they do not
assume the outgoing error is already small. The standing work theorem
combines the reference estimates with that exact update.
\code{standing\_live\_slow\_window} closes induction from two matching
initial layers. The link budget grows at most exponentially in the
fixed slow horizon, with a rate independent of mesh, step and number of
layers. A link-size bound of order $\varepsilon^{5/2}$ is within
the weak-field allowance for sufficiently fine meshes and gives the
scaled uniform rate $O(\sqrt{\varepsilon})$ for both fields.

One small fixed dilation $b>0$ reduces profile coefficients in the
admissibility inequalities without allowing the rescaled central
amplitude to vanish. \code{weighted\_standing\_reference\_ready}
supplies the same samples for both defect and norm budgets.
No external regulator or altered action is introduced to enforce
the standing behavior.

\section{Uniform slow-time convergence and phase readout}
The owner headline theorem, in notation \eqref{eq:sampling}, reads
as follows; the order of the quantifiers is essential.
\begin{theorem}[Checked standing convergence]\label{thm:main}
There exist a positive shooting amplitude $a$, a log-radius parameter
$t_0\in\R$, a limit $\ell>1$, a finite weight bound $M\ge0$
satisfying the weighted stationary-profile certificate, and $b\in(0,1]$,
such that for every $T\ge0$ there exist $C>0$ and $\eta>0$
with the following property. For any $0<t\le\eta$ and
$0<h\le \min(1/32,t^2)$, take the samples and exact roots
of \eqref{eq:sampling}--\eqref{eq:root}.
The two-layer preparation satisfies
\begin{equation}
 \frac{|p_0|}{t^4}=\frac{6\sqrt2}{19}b^4 a>0.
\label{eq:nonvanishing}
\end{equation}
For every integer layer $n\ge0$ with $nht^4\le T$ and
every site $i\in\Z^3$,
\begin{align}
 \left|\frac{p_{{\rm live},i}^n-w_h^n p_i}{t^4}\right|
  &\le Ct,\nonumber\\
 \left|\frac{c_{{\rm live},i}^n-c_i}{t^4}\right|
  &\le Ct,\label{eq:jointbound}\\
 \left|\frac{\overline{z_h}^{\,n}p_{{\rm live},i}^n
       -e^{-\ii\omega nht^4}p_i}{t^4}\right|
  &\le Ct+\mathcal E(h,t;T,\omega).\nonumber
\end{align}
Here $\mathcal E$ is the explicit continuum phase defect described
below.
\end{theorem}
This is the declaration
\code{choquard\_live\_slow\_time\_convergence} in namespace
\code{C19SchrodingerPoisson}. It uses the norm in $\C$
and includes the weighted-profile predicate in the existential
statement. Thus it gives controlled convergence of the two live
fields to one specified standing family over all compatible
approaches to zero, not only a convergent subsequence or numerical run.
In weak-coordinate notation, $Ct=C\sqrt{\varepsilon}$; the fixed
horizon $T$ corresponds to up to order $\varepsilon^{-2}$ in native
coordinate time.

Let $e=t^4$, $k=361+38e\omega$, and
$d(h,k)=\sqrt{k(1-h^2k/4)}$. The identity
\begin{equation}
 \frac{d(h,k)-d(h,361)}{e}
 =
 \frac{38\omega[1-h^2(k+361)/4]}{d(h,k)+d(h,361)}
\label{eq:divdiff}
\end{equation}
provides a continuous extension of the normalized one-tick relative
phase increment. The real root difference is $-h^2(k-361)/2$.
Consequently 
\begin{align}
 D(h,e;\omega)&=\overline{z_h}\left(
 -19h\omega-\ii\,\frac{38\omega[1-h^2(k+361)/4]}
 {d(h,k)+d(h,361)}\right),\nonumber\\
 \overline{z_h}w_h-1&=he D(h,e;\omega),\qquad
 D(h,e;\omega)\longrightarrow-\ii\omega.
\label{eq:phase}
\end{align}
The extended expression is continuous at the origin with denominator
limit 38. Telescoping the difference of two unit powers and controlling
the exponential one-tick remainder gives
\begin{equation}
 \mathcal E(h,t;T,\omega)=T\left[
 |D(h,t^4;\omega)+\ii\omega|+ht^4\omega^2\right].
\label{eq:phasebound}
\end{equation}
The second accepted declaration
\code{standing\_uniform\_error\_tends\_to\_zero}
proves $Ct+\mathcal E(h,t;T,\omega)\to0$ as
$(h,t)\to(0,0)$ for fixed $C,T,\omega$ in the displayed continuous
bound. Together with Theorem~\ref{thm:main}'s compatibility conditions,
it gives the uniform demodulated phase and tracking limit.
The continuum phase is not assumed equal to the lattice phase at
finite resolution.

\section{Scope and remaining questions}
The result is a checked existence and joint tracking theorem for
one nonzero standing Schr\"odinger--Poisson profile, built from
the fixed C19 action in its polarized invariant sector. A real
comparison potential does not freeze the complex live regulator.
The continuum frequency and coupled source are mathematical
coefficients in lattice units. There is no measurement of a
physical mass, Newton's constant, ruler or clock in the theorem.

The owner also verifies full-spectrum \emph{conditional} stability
for two live error rows including both massive roots, and a regulator
adiabatic estimate under explicit spectral forcing and time-variation
bounds. Near zero momentum an inverse-square majorant is integrable
in three dimensions; these estimates alone do not supply the
necessary nonlinear forcing budgets for general evolving profiles.
A native charge transport law and Green-function response isolate the
source and its variation. A separate finite-window witness prepared
from a point source is weaker than the standing limit because its
guaranteed amplitude can shrink with the window. The periodic
unneutralized nonzero matter-source preparation is separately
excluded by \code{periodic\_poisson\_zero\_source}.
The accepted headline uses the infinite lattice and quiet far field,
not an occupied ambient background, finite periodic box, arbitrary
perturbed state, particle stability or full Einstein gravity.
General time-dependent convergence and physical identification
remain open.

\section{Formal verification and reproducibility}\label{sec:repro}
The immutable owner source for this exposition is
\begin{quote}\small
\href{https://github.com/gpartin/LeanSchrodingerPoissonDerivation/tree/c3f32afee05230e9efe7eefd585f81a0fec39e6e}{LeanSchrodingerPoissonDerivation at \code{c3f32afee05230e9e}}\\
Full Git revision: \nolinkurl{c3f32afee05230e9efe7eefd585f81a0fec39e6e}.
\end{quote}
Its proof chain and remaining open work are documented by
\href{https://github.com/gpartin/LeanSchrodingerPoissonDerivation/blob/c3f32afee05230e9efe7eefd585f81a0fec39e6e/DERIVATION.md}{DERIVATION.md}
and
\href{https://github.com/gpartin/LeanSchrodingerPoissonDerivation/blob/c3f32afee05230e9efe7eefd585f81a0fec39e6e/RED_TEAM.md}{RED\_TEAM.md}.
The pinned toolchain is Lean 4.36.0. Dependency revisions in the owner manifest are:
\begin{quote}\small
Mathlib: \nolinkurl{fc4f59e577feb1a4956671bc04ac18aaaf8cd842}\\
C19Core: \nolinkurl{c4cc12f3c6b4e99cc7c6a2ce7bc9d0134d7729b7}\\
LeanSchrodingerDerivation:\\
\nolinkurl{27c3d0b032cb0b7c6a372ef8279217545df042cf}\\
LeanGravityDerivation:\\
\nolinkurl{30d1f8021e5a92440edffeafe0f12152df7ef09a}.
\end{quote}
An independent reader can check out the owner revision and run
\code{python -X utf8 verify.py} with its pinned toolchain and manifest.
The \href{https://github.com/gpartin/LeanSchrodingerPoissonDerivation/actions/runs/52226691113}{owner Lean verification workflow}
at the corresponding PR head succeeded. The owner PR reports
97 modules audited and standard Lean foundations only. The
\href{https://github.com/gpartin/LeanSchrodingerPoissonDerivation/pull/5}{owner PR \#5}
was merged with the accepted source tree unchanged.

The external LeanPool project is
\href{https://github.com/LeanPool/lean-pool/pull/1718}{PR \#1718},
merged December 28, 2026, at revision
\nolinkurl{b326c62aad88912116f00cabf21d36275032b80b}.
The \href{https://github.com/LeanPool/lean-pool/blob/b326c62aad88912116f00cabf21d36275032b80b/LeanPool/projects/schrodinger-poisson-convergence.yaml}{verified project card}
explicitly identifies the owner pin and two main declarations.
Its Lean Action CI
\href{https://github.com/LeanPool/lean-pool/actions/runs/52268257334}{run 52268257334}
and seven other workflows for the final submitted revision passed.
The reviewed port reuses prior native recurrence, Green-function
and phase-pairing modules and does not alter existing reviewed proofs.
The PR records standard Lean foundations for the headline
declarations. Its precheck reports 105 modules and 1,593
declarations, not 1,593 independent physics results.
\cite{Owner,Pool} We cite the verification records rather than claiming a fresh
clean-checkout rebuild of the entire pool for this manuscript.

\begin{center}\small
\begin{tabular}{@{}p{0.45\linewidth}p{0.49\linewidth}@{}}
\toprule
Owner file & Role in the checked result\\
\midrule
\code{Native.lean}, \code{Scaling.lean} & Exact polarized force and higher native terms.\\
\code{Consistency.lean} & Joint local residual under sampling assumptions.\\
\code{ChoquardWeightedProfile.lean} & Constructed nonzero weighted stationary profile.\\
\code{StandingReference.lean} & Two-layer preparation, native evolution identity, spatial residual split.\\
\code{StandingWeightedCertificate.lean} & Weighted derivatives and nonlinear residual certificate.\\
\code{StandingSlowWindow.lean} and linked stability modules & Full-window live nonlinear propagation.\\
\code{ChoquardLiveConvergence.lean} & Headline uniform slow-time convergence.\\
\code{StandingPhaseReadoutLimit.lean} & Vanishing combined tracking and phase bound.\\
\bottomrule
\end{tabular}
\end{center}

\section*{Declarations}
This is an independent mathematical research preprint. Greg D. Partin
directed the research; the Lean proof development, port and manuscript
preparation used AI assistance, including ChatGPT/Codex. Exact historical
model versions were not recorded. The code retains its MIT license;
the manuscript is licensed
\href{https://creativecommons.org/licenses/by-nc-nd/4.0/}{CC BY-NC-ND 4.0}.
No experimental data or simulated trajectories establish the headline
theorem. Verification by Lean and acceptance by LeanPool are not
empirical evidence of a physical substrate.

\end{document}